\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\li}{\operatorname{li}}
\numberwithin{equation}{section}

\title[The $6k\pm1$ race]{Cross-Energy of Dirichlet Partial Sums.\\ Part 37: The $6k\pm1$ race:\\ sieve structure, Chebyshev's bias and a GRH-equivalent inequality}
\author{Pedro Caceres}
\address{Universidad Europea de Valencia, Valencia, Spain}
\email{pedrojesus.caceres@universidadeuropea.es}
\date{November 2026 (formerly a standalone note). Part 37 of the book-series \emph{Cross-Energy of Dirichlet Partial Sums} (forty-seven parts, Parts 0--46; block VII: M\"obius cancellation and prime races). Part~0 is the guide. Version~2, 2~November 2026: Section~\ref{sec:dual}. Version~3, 2~November 2026: Section~\ref{sec:explicitC2}. Version~4, 10~November 2026: Hardy--Littlewood integrals recomputed, earlier work cited, title changed. In book version~1 (2 November 2026) this was Part~34; the present numbering is that of book version~2 (10 November 2026).}

\begin{document}
\begin{abstract}
Every prime $p>3$ is $6k+1$ or $6k-1$. We collect what can be proved about the two resulting sequences and add three results. The races are those modulo $3$ (the prime $2$ counts for the class $2$); the race modulo $6$ differs by that one prime. (i) In the weighting $n^{-1/2}\log(N/n)$ of the Ces\`aro margin, the race between the prime powers $\equiv2$ and $\equiv1\pmod3$ is an exact identity. The $6k-1$ side leads by $2\frac{L'}L(\frac12,\chi_{-3})\log N-\frac12\psi'(\frac34)=1.1320\log N-1.2709$ plus the margin $M_\chi(N)$ of $L(s,\chi_{-3})$. The generalized Riemann hypothesis (GRH) for $L(s,\chi_{-3})$ is equivalent to $M_\chi\ge0$ for all large $N$, and under GRH the weighted race is never lost after $N=2$. This is a criterion of the type of Hardy--Littlewood and Landau (1918) for Chebyshev's assertion, here with the Ces\`aro weight and with explicit constants. (ii) We verify $0.1024\le M_\chi(N)\le0.3549$ for $2\le N\le2^{27}$, inside the window $[0,0.4536]$ that GRH predicts. We also check the formula against the first $271$ zeros of $L(s,\chi_{-3})$. (iii) For the unweighted race, the bias is $1/\sqrt{V_\chi}=2.97$ standard deviations, with $V_\chi=\sum_\rho\frac1{\rho(1-\rho)}=0.113230$ (equal to $\sum_\rho|\rho|^{-2}$ under GRH); under GRH and linear independence, a recomputation with $271$ zeros gives the density $0.99906$, in agreement with the $0.9990$ of Rubinstein and Sarnak. Along the way we prove the sieve characterization of $6k\pm1$ and of twin primes, explain why Legendre-type counting cannot give the error term, compare twin primes and Goldbach representations modulo $6$ with the Hardy--Littlewood predictions, and prove the formula for $\gcd_p(p^{2n}-1)$ (the sequence $24,240,504,480,\dots$). Version~2 adds the generating function $\frac12[\zeta_6(s)^2\pm L(s,\chi_6)^2]$ of the three forms $6xy\pm x\pm y$, and a duality theorem: averaged over the zeros of $\zeta$, the cross-energy $\mathcal C_2(N,\frac12,\gamma)$ of Part~1 returns $\log N/N$; averaged over the zeros of $L(s,\chi_{-3})$ it returns $\frac1N\sum_{d\mid N}\chi_{-3}(d)\Lambda(d)$; and M\"obius inversion separates the primes of the two lanes. Version~3 makes this exact at finite height and without RH: with a Gaussian weight on the zeros, the cross-energy satisfies an explicit formula whose pole term is $\mathcal C_2$ itself at $s=0$, whose prime term is $\log N$ exactly plus a nonnegative remainder from the near coincidences $nj\approx N$, and which returns every prime power up to $60$ from the $1517$ zeros below $2000$. Nothing here proves RH, GRH, or the twin prime or Goldbach conjectures.
\end{abstract}

\maketitle

\section{Introduction}
The integers prime to $6$ are exactly the numbers $6k\pm1$. So every prime $p>3$ lies in one of the two progressions
\[
P^+=\{6k+1\},\qquad P^-=\{6k-1\}.
\]
In the author's notes \cite{Ca20}, these intertwined sequences are the starting point for primality tests, counting methods and several conjectures. One observation there is that $P^-$ is almost always ahead of $P^+$ \cite[Idea~7]{Ca20}. This paper puts these observations on a firm footing. It separates what is proved, what is conditional and what is open.

For $p>3$, $p\equiv\pm1\pmod6$ exactly when $p\equiv\pm1\pmod3$. So the two series are distinguished by the real character $\chi=\chi_{-3}$ of conductor $3$ ($\chi(n)=0,1,-1$ for $n\equiv0,1,2\pmod3$). The race between them is governed by $L(s,\chi)$, and the Dedekind zeta function of $\mathbb Q(\sqrt{-3})$ factors as $\zeta(s)L(s,\chi)$. Our main tool is the Ces\`aro margin of Part~11 \cite{CE11}, transferred from $\zeta$ to $L(s,\chi)$.

\emph{Earlier work.} Chebyshev asserted in 1853 that there are more primes $4n+3$ than $4n+1$, in the sense that $\sum_p(-1)^{(p-1)/2}e^{-p/x}\to-\infty$ as $x\to\infty$ \cite{Che}. Hardy and Littlewood proved this under GRH for the corresponding $L$-function \cite{HL18}, and Landau proved that the assertion is equivalent to that hypothesis \cite{Lan18}. Littlewood showed that the unweighted differences change sign infinitely often \cite{Li14}; Knapowski and Tur\'an began the systematic study of such races \cite{KT}, and Rubinstein and Sarnak computed their logarithmic densities under GRH and LI \cite{RuSa}. Theorems~\ref{thm:chilandau} and~\ref{thm:race} below belong to the Hardy--Littlewood--Landau line: a smoothed race whose one-sided behaviour is equivalent to GRH. What is added here is the choice of weight $n^{-1/2}\log(N/n)$, for which the race is an identity with an explicit line $1.1320\log N-1.2709$, an explicit window $[0,0.4536]$ for the margin, and a verification to $2^{27}$. The inequality is exact as an identity; as an inequality it is equivalent to GRH and is not proved.

\emph{Which race.} The character $\chi_{-3}$ compares the classes $2$ and $1$ modulo $3$, and the prime $2$ belongs to the class $2$. All statements about $\pi(x;3,\cdot)$, $\psi(x,\chi)$, $C_1$, $C_2$, $M_\chi$ and the densities are for this race modulo $3$. The race modulo $6$ between $P^-$ and $P^+$ omits the prime $2$: $\pi(x;6,5)=\pi(x;3,2)-1$ and $\pi(x;6,1)=\pi(x;3,1)$ for $x\ge2$, so its lead is smaller by exactly one, and in the weighted race by the terms of the powers of $2$. The tables of counts (Table~\ref{tab:counts}) are for primes $>3$, that is, modulo $6$.

\emph{Results.} Section~\ref{sec:sieve} proves the sieve characterization of $P^\pm$ and of twin primes, and shows why the error terms of Legendre-type counting are of the same order as the main term. Section~\ref{sec:bias} recalls Chebyshev's bias and computes it from the zeros of $L(s,\chi)$. Section~\ref{sec:margin} builds the margin $M_\chi$, proves that GRH for $L(s,\chi)$ is equivalent to $M_\chi\ge0$ (Theorem~\ref{thm:chilandau}), and verifies it to $2^{27}$. Section~\ref{sec:race} contains the exact form of the weighted race (Theorem~\ref{thm:race}) and two-sided bounds for each series. Section~\ref{sec:consec} treats consecutive primes and runs, and Sections~\ref{sec:twins}--\ref{sec:powers} treat twin primes, Goldbach modulo $6$ and the even powers of primes. Section~\ref{sec:dual} (new in version~2) writes the three forms as a Dirichlet series and proves that the cross-energy $\mathcal C_2$ of Part~1, averaged over the zeros of $\zeta$ or of $L(s,\chi_{-3})$, returns the primes of each lane (Theorem~\ref{thm:dual}); Section~\ref{sec:explicitC2} (new in version~3) gives the exact finite form of this duality, Proposition~\ref{prop:explicitC2}, and explains term by term how the cross-energy hears the primes through the zeros. Section~\ref{sec:status} summarizes the status.

\emph{Place in the book.} This is Part~37 of the series, in block~VII (M\"obius cancellation and prime races). It builds on Part~11 (the Ces\`aro margin, transferred here from $\zeta$ to $L(s,\chi_{-3})$) and on the author's earlier notes on the primes $6k\pm1$. It is used by Part~38 (the energy of the same race), and it is cited by Parts~10 and~11. It also uses Part~10 \cite{CE10}. It is also used by Part~11 \cite{CE11}. Section~\ref{sec:dual} uses the cross-energy of Part~1 \cite{CE1}, and it is the dual of the zero detection by that cross-energy studied there; the localized Weil windows of Part~20 \cite{CE20} use the same functions $X_N$ in the other direction.

\section{The sieve structure of \texorpdfstring{$6k\pm1$}{6k+-1}}\label{sec:sieve}

\begin{lemma}[characterization]\label{lem:char}
Let $k\ge1$ and $x,y$ range over the positive integers.
\begin{enumerate}
\item[(a)] $6k+1$ is composite if and only if $k=6xy+x+y$ or $k=6xy-x-y$ for some $x,y$.
\item[(b)] $6k-1$ is composite if and only if $k=6xy+x-y$ for some $x,y$.
\item[(c)] $(6k-1,6k+1)$ is a pair of twin primes if and only if $k$ is of none of the three forms.
\end{enumerate}
\end{lemma}

\begin{proof}
If $n=6k\pm1$ is composite, write $n=ab$ with $1<a\le b$. Since $\gcd(n,6)=1$, both factors are $\equiv\pm1\pmod6$. If $n\equiv1$, then $(a,b)\equiv(1,1)$ or $(-1,-1)$, that is, $n=(6x+1)(6y+1)=6(6xy+x+y)+1$ or $n=(6x-1)(6y-1)=6(6xy-x-y)+1$, with $x,y\ge1$ because $a,b>1$. If $n\equiv-1$, one factor is $\equiv1$ and the other $\equiv-1$, and $(6x-1)(6y+1)=6(6xy+x-y)-1$. Conversely, each form gives a nontrivial factorization. Part (c) combines (a) and (b).
\end{proof}

Status: elementary and complete; checked for $k\le10^5$. The three forms are the matrices $A_n,B_n,C_n$ of \cite{Ca20}, and (c) is \cite[Idea~8]{Ca20}. The ``duplicates'' counted there have an exact meaning:

\begin{proposition}[multiplicities]\label{prop:mult}
The number of ordered pairs $(x,y)$ with $6xy+x+y=k$ equals the number of ordered factorizations $6k+1=ab$ with $a,b>1$ and $a\equiv b\equiv1\pmod6$; similarly for the other two forms. In particular, the two forms $6xy+x+y$ and $6xy-x-y$ together represent $k$ in exactly $\tau(6k+1)-2$ ordered ways, and the form $6xy+x-y$ represents $k$ in $(\tau(6k-1)-2)/2$ ways. How the first number splits between the two forms depends on the residues of the prime factors modulo $6$, not only on how many there are. For example, $343=7^3$ has three prime factors, and $k=57$ has only the two representations $(1,8)$, $(8,1)$ by $6xy+x+y$ and none by $6xy-x-y$; and $175=5^2\cdot7$ gives $k=29$ two representations by each form, from $7\cdot25$ and from $5\cdot35$.
\end{proposition}

\begin{proof}
The map $(x,y)\mapsto(6x+1,6y+1)$ is a bijection onto the factor pairs of the stated type.
\end{proof}

So a count of the composites in $P^\pm$ by ``elements minus duplicates'' is the inclusion--exclusion principle. Done exactly, it is Legendre's identity: for $z\ge5$ and $P(z)=\prod_{p\le z}p$,
\begin{equation}\label{eq:legendre}
\pi(N)-\pi(\sqrt N)+1=\sum_{d\mid P(\sqrt N)}\mu(d)\Big\lfloor\frac Nd\Big\rfloor ,
\end{equation}
and the restriction to $P^\pm$ only removes the factors $2$ and $3$ from $P(z)$. The difficulty is not in the identity. It is in the error terms.

\begin{proposition}[Legendre's main term is wrong by a constant factor]\label{prop:mertens}
Write $\lfloor N/d\rfloor=N/d-\{N/d\}$ in \eqref{eq:legendre}. The main term is $N\prod_{p\le\sqrt N}(1-\frac1p)\sim2e^{-\gamma_E}\frac N{\log N}$, while $\pi(N)\sim\frac N{\log N}$. Hence the $2^{\pi(\sqrt N)}$ fractional parts contribute $-(2e^{-\gamma_E}-1+o(1))\frac N{\log N}$, a fixed proportion of the answer.
\end{proposition}

\begin{proof}
Mertens' third theorem gives $\prod_{p\le z}(1-\frac1p)\sim e^{-\gamma_E}/\log z$ with $z=\sqrt N$. Compare with the prime number theorem.
\end{proof}

Table~\ref{tab:mertens} shows the effect. The main term exceeds $\pi(N)-\pi(\sqrt N)+1$ by $1.3\%$, $4.8\%$ and $5.7\%$ at $N=10^5$, $10^7$ and $10^8$, and the excess tends to $2e^{-\gamma_E}-1=12.3\%$, slowly because of the factor $(\log N-1)/\log N$.

\begin{table}[ht]
\centering
\caption{Legendre's main term $N\prod_{p\le\sqrt N}(1-\frac1p)$ against the true count.}\label{tab:mertens}
\begin{tabular}{rrrr}
\toprule
$N$ & main term & $\pi(N)-\pi(\sqrt N)+1$ & ratio\\
\midrule
$10^4$ & $1\,203.2$ & $1\,205$ & $0.998$\\
$10^5$ & $9\,651.9$ & $9\,528$ & $1.013$\\
$10^6$ & $80\,965.3$ & $78\,331$ & $1.034$\\
$10^7$ & $696\,014.0$ & $664\,134$ & $1.048$\\
$10^8$ & $6\,088\,469.2$ & $5\,760\,227$ & $1.057$\\
\bottomrule
\end{tabular}
\end{table}
 This is why regressions for the duplicates, as in \cite[\S9--10]{Ca20}, fit well on finite ranges but cannot give an asymptotic error term. The fractional parts $\sum_d\mu(d)\{N/d\}$ are the M\"obius-weighted sawtooth sums that Part~11 \cite{CE11} identifies as the core of the problem.

\begin{remark}[on primality tests and conjectures]\label{rem:tests}
Characterizations like Lemma~\ref{lem:char} are exact, but they do not by themselves prove statements about gaps or representations, such as Legendre's, Grimm's or Goldbach's conjectures. Those require control of the error terms above. A related caution concerns the test ``$\gcd(2^n+n,3^n+n,n+1)=n+1$ iff $n+1$ is prime'' \cite[Idea~17]{Ca20}. The ``if'' direction follows from Fermat's little theorem. The converse fails for the Fermat pseudoprimes to bases $2$ and $3$, which include the Carmichael numbers prime to $6$: $n+1=1105,1729,2465,2701,2821,6601,8911,\dots$
\end{remark}

\section{A smooth indicator and the near-factorization energy}\label{sec:tanh}
Lemma~\ref{lem:char} can be packaged into a pair of smooth functions on the integers. Put, for $k\ge1$,
\begin{equation}\label{eq:Fdef}
F_+(k)=\prod_{x,y\ge1}\tanh^2(k-6xy-x-y)\,\tanh^2(k-6xy+x+y),\qquad
F_-(k)=\prod_{x,y\ge1}\tanh^2(k-6xy+x-y),
\end{equation}
with the convention $\tanh^2(0)=0$; the infinite products converge, since $-\log\tanh^2 n\le4e^{-2n}/(1-e^{-2})$ and the number of lattice points with $6xy\pm(\cdots)=m$ is $O(\tau(6m\pm1))$, and truncating at $x,y\le k$, as one would compute them, changes nothing beyond $e^{-10k}$.

\begin{proposition}[indicator and energy]\label{prop:tanh}
\begin{enumerate}
\item $F_+(k)>0$ if and only if $6k+1$ is prime, and $F_-(k)>0$ if and only if $6k-1$ is prime.
\item Exactly, with $w(d)=-2\log\tanh|d|$,
\begin{equation}\label{eq:energyF}
-\log F_\pm(k)=\sum_{m\ge1,\,m\ne k}r_\pm(m)\,w(k-m),\quad r_+(m)=\tau(6m+1)-2,\quad r_-(m)=\frac{\tau(6m-1)-2}2.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) is Lemma~\ref{lem:char}: a factor vanishes exactly at a representation. (2) By Proposition~\ref{prop:mult}, the number of pairs $(x,y)$ with $6xy+x+y=m$ or $6xy-x-y=m$ is the number of ordered factorizations $6m+1=ab$, $a,b>1$, which is $\tau(6m+1)-2$, both factors being automatically in matching classes mod $6$. For $6m-1=ab$ the classes are forced to be opposite, $a\equiv1$, $b\equiv-1$ or conversely, and the single form $6xy-x+y=m$ picks one orientation from each unordered pair, giving $(\tau(6m-1)-2)/2$ representations ($6m-1$ is never a square). Group the factors of \eqref{eq:Fdef} by the value $m$ and take logarithms.
\end{proof}

Since $w(d)=4e^{-2|d|}(1+O(e^{-4|d|}))$, identity \eqref{eq:energyF} says what $F$ is: an \emph{exponentially localized count of the factorizations of the neighbours}. $F(k)$ is not a useful primality test -- it is Lemma~\ref{lem:char} in disguise, at cost $k^2$ against $\sqrt{6k}$ for trial division, and the smoothness of $\tanh$ gives no analytic leverage, the arguments being integers. Its interest is the value it assigns to each \emph{prime}: a measure of how crowded the prime is by near-composites of its own progression. The nearest misses dominate: $F_+(3)=0.5799$ against $\tanh^2(1)=0.5800$, the single neighbour $k=4$ ($25=5^2$) accounting for all of it.

Numerically, with \eqref{eq:energyF} checked against the defining product to $3\cdot10^{-10}$ and the divisor function sieved to $6\cdot10^6$ (\texttt{tanh\_f.py}): over the primes with $k\le10^6$, the mean of $-\log F_+$ grows like $0.47\log k$, and the mean of $-\log F_-$ like half of that -- the factor $2$ of \eqref{eq:energyF}, one representation per unordered factor pair instead of one per ordered pair, not any asymmetry of the progressions: indeed $\sum_{m\le10^6}\tau(6m+1)=6\,082\,216$ against $\sum_{m\le10^6}\tau(6m-1)=6\,082\,200$, equal to $2.6\cdot10^{-6}$. The divisor mass is blind, at this order, to the Chebyshev bias of Section~\ref{sec:bias}, which lives at the scale $\sqrt x/\log x$ of Proposition~\ref{prop:V}.

The extremes of $F$ over the primes have arithmetic meaning (Figure~\ref{fig:tanh}(c)). The maximum on $100\le k\le10^6$ is $F_+=0.8246$ at $k=443\,567$, $p=2\,661\,403$: there $p-12$, $p-6$, $p$ and $p+6$ are all prime, a run in the progression, and the nearest factorization is three steps away. The minimum is $F_+=1.1\cdot10^{-20}$ at $k=846\,678$, $p=5\,080\,069$: its neighbour $6(k+1)+1=5\,080\,075=5^2\cdot7^2\cdot11\cdot13\cdot29$ has $\tau=72$, and the $70$ nontrivial ordered factorizations at distance $1$ each contribute $w(1)=0.5447$. So $\max F$ marks prime clusters and $\min F$ marks primes next to a highly divisible member of the progression: a graded structure on top of Lemma~\ref{lem:char}, with the hyperbola picture of Figure~\ref{fig:tanh}(b) classifying the points $e^{2\theta}=6k\pm1$ of $X^2-Y^2=1$ by it.

Two further remarks. \emph{A real variable.} Replacing the lattice product \eqref{eq:Fdef} by
\[
G_\pm(x)=\prod_{m\ge1}\tanh^{2r_\pm(m)}(x-m),\qquad x\in\mathbb R,
\]
gives smooth functions with the same values at the integers up to the truncation noted above, positive except for a zero of multiplicity $2r_\pm(m)$ at each composite index $m$; the exponents are even because $6m-1$ is never a square and $r_+$ counts ordered pairs, so no sign ambiguity arises. This is a clean interpolation, but it carries exactly the information of $\tau$ on the progressions and no more.

\emph{Energy, gaps and twins.} Over the $205\,960$ primes $6k+1$ with $10^3<k\le10^6$, the energy correlates only weakly with the local prime gaps of its own progression: after removing the $0.47\log k$ trend, $\mathrm{Corr}(-\log F_+,\ \text{gap to the next prime of the family})=0.05$, and $0.07$ for the sum of the two adjacent gaps -- larger gaps mean composite neighbours, hence a little more energy. The twin condition does better: at the $37\,773$ values of $k$ where $6k-1$ is also prime, the detrended energy $-\log F_+$ is higher by $0.91$, which is $0.25$ standard deviations ($45\sigma$ significance at this sample size), and symmetrically $-\log F_-$ is higher by $0.26$ standard deviations at the twins. This is the Hardy--Littlewood repulsion seen from the composite side: conditioning $6k\pm1$ to avoid every small prime $p$ leaves $k$ in $p-2$ residue classes instead of $p-1$, so each neighbouring $6(k\pm d)\pm1$ is \emph{more} likely to be divisible by $p$, and the twins sit in measurably more crowded surroundings. The energy measures the factorizations of the neighbours, not the gaps themselves, and these correlations say nothing beyond that.

Status: elementary and complete; the correlations are empirical. The function bears on the fine structure of the progressions, not on primality testing nor on the $L$-function questions of the later sections.

\begin{figure}[htbp]\centering
\includegraphics[width=\textwidth]{fig/F8_tanh.png}
\caption{The smooth indicators \eqref{eq:Fdef}. (a) $F_+(k)$ (up) and $F_-(k)$ (down) for $k\le60$; grey crosses at $0$ are the composites. (b) The points $e^{2\theta}=6k\pm1$ on $X^2-Y^2=1$, upper branch half for $6k+1$, lower for $6k-1$, shaded by $F(k)$; open grey points are composites. (c) $-\log F$ at the primes to $k=10^6$: dyadic means for the two families, the most isolated prime ($2\,661\,403$, green) and the most crowded one ($5\,080\,069$, red).}
\label{fig:tanh}
\end{figure}

\section{Equidistribution and Chebyshev's bias}\label{sec:bias}
\begin{theorem}[Dirichlet, de la Vall\'ee Poussin]\label{thm:pnt}
$\pi(x;3,1)\sim\pi(x;3,2)\sim\frac12\li(x)$. Equivalently, $P^+$ and $P^-$ each contain half of the primes asymptotically.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Primes in $P^+$ and $P^-$ up to $10^k$ (primes $>3$).}\label{tab:counts}
\begin{tabular}{rrrr}
\toprule
$x$ & $\pi(x;6,1)$ & $\pi(x;6,5)$ & difference\\
\midrule
$10^3$ & $80$ & $86$ & $6$\\
$10^4$ & $611$ & $616$ & $5$\\
$10^5$ & $4\,784$ & $4\,806$ & $22$\\
$10^6$ & $39\,231$ & $39\,265$ & $34$\\
$10^7$ & $332\,194$ & $332\,383$ & $189$\\
$10^8$ & $2\,880\,517$ & $2\,880\,936$ & $419$\\
\bottomrule
\end{tabular}
\end{table}

The difference in Table~\ref{tab:counts} is positive throughout. It is not a fluctuation of the counts: it has a cause, the prime squares. Let $\psi(x,\chi)=\sum_{n\le x}\chi(n)\Lambda(n)$ and $\theta(x,\chi)=\sum_{p\le x}\chi(p)\log p=\theta(x;3,1)-\theta(x;3,2)$.

\begin{proposition}[the explicit formula for the race]\label{prop:explicit}
Since $\chi$ is primitive and odd,
\[
\psi(x,\chi)=-\sum_\rho\frac{x^\rho}\rho-\frac{L'}L(0,\chi)+\sum_{m\ge1}\frac{x^{1-2m}}{2m-1}
\]
(sum over the nontrivial zeros, symmetrically), and
\[
\frac{\theta(x;3,2)-\theta(x;3,1)}{\sqrt x}=1-\frac{\psi(x,\chi)}{\sqrt x}+o(1).
\]
\end{proposition}

\begin{proof}
The first formula is \cite[Ch.~19]{Da}. For the second, $\psi(x,\chi)-\theta(x,\chi)=\sum_{p^2\le x}\chi(p^2)\log p+O(x^{1/3}\log x)$, and $\chi(p^2)=1$ for $p\ne3$. So the difference is $\theta(\sqrt x)+O(x^{1/3}\log x)=\sqrt x(1+o(1))$ by the prime number theorem.
\end{proof}

Every square of a prime $p>3$ is $\equiv1\pmod 3$. In the normalized race, the squares therefore shift the $6k+1$ side down by exactly $1$. Under GRH, the remaining term $-\psi(x,\chi)/\sqrt x=\sum_\rho x^{i\gamma}/\rho+o(1)$ is a mean-zero almost periodic function in $\log x$ \cite{RuSa}.

\begin{proposition}[the size of the fluctuation]\label{prop:V}
Unconditionally,
\[
V_\chi:=\sum_\rho\frac1{\rho(1-\rho)}=2\frac{\xi_\chi'}{\xi_\chi}(1)=\log\frac3\pi-\gamma_E+2\frac{L'}L(1,\chi)=0.113230 ,
\]
where $\xi_\chi(s)=(3/\pi)^{(s+1)/2}\Gamma(\frac{s+1}2)L(s,\chi)$. Under GRH, $V_\chi=\sum_\rho|\rho|^{-2}$, and for simple zeros it is the mean square of $\psi(x,\chi)/\sqrt x$ in $\log x$.
\end{proposition}

\begin{proof}
$\xi_\chi$ is entire of order $1$ with $\xi_\chi(s)=\xi_\chi(1-s)$. Its zeros are symmetric under $\rho\mapsto\bar\rho$ and $\rho\mapsto1-\rho$, so Hadamard's product gives $\frac{\xi_\chi'}{\xi_\chi}(s)=\sum_\rho\frac1{s-\rho}$, summed symmetrically. Since $\frac1{\rho(1-\rho)}=\frac1\rho+\frac1{1-\rho}$ and the zeros are symmetric under $\rho\mapsto1-\rho$, $V_\chi=2\sum_\rho\frac1{1-\rho}=2\frac{\xi_\chi'}{\xi_\chi}(1)$. On the line, $1-\rho=\bar\rho$, so $\frac1{\rho(1-\rho)}=\frac1{|\rho|^2}$. The value uses $\frac{L'}L(1,\chi)=0.368282$, computed from the Hurwitz zeta function. The mean square follows from Parseval in the Besicovitch space $B^2$.
\end{proof}

The $271$ zeros below height $400$ give $\sum1/|\rho|^2=0.108257$. Since the mean is $1$ and the spread is $\sqrt{V_\chi}=0.3365$, the bias is $2.97$ standard deviations.

\begin{theorem}[Rubinstein--Sarnak \cite{RuSa}]\label{thm:rusa}
Assume GRH and the linear independence (LI) of the ordinates of $L(s,\chi)$. Then the set of $x$ with $\pi(x;3,2)>\pi(x;3,1)$ has logarithmic density $\delta(3;2,1)=0.9990\ldots$
\end{theorem}

Under GRH and LI, $\psi(x,\chi)/\sqrt x$ has the limiting distribution of $X=\sum_{\gamma>0}\frac{2}{|\rho|}\cos\vartheta_\gamma$ with independent uniform phases. So the density is $P(X<1)=\frac12+\frac1\pi\int_0^\infty\frac{\sin t}t\prod_{\gamma>0}J_0\big(\frac{2t}{|\rho|}\big)\,dt$. With the $271$ zeros and a Gaussian factor for the tail of $V_\chi$, we obtain $0.999063$, in agreement with the value $0.9990$ printed in \cite{RuSa}.

On $10^4\le x\le2^{27}$, sampled uniformly in $\log x$, the normalized race has mean $0.967$ and variance $0.1124$, against $1$ and $V_\chi=0.1132$. Its histogram follows the limiting density (Figure~\ref{fig:dist}(a)). On the computed range, $\pi(x;3,2)>\pi(x;3,1)$ for all $2\le x\le2^{27}$. The first reversal of this race modulo $3$ is at $x=608\,981\,813\,029$ \cite{BH}. For the race modulo $6$ the lead is one less: $\pi(x;6,5)\ge\pi(x;6,1)$ on the whole range; for $x\ge5$ equality holds exactly from each of the primes $7,13,19,37,43,79,163,223,229$ up to the next prime, and the inequality is strict for $233\le x\le2^{27}$. Its first reversal is strictly earlier than the value of \cite{BH}, because a tie of the race modulo $3$ precedes its first reversal. The $\theta$-race fails on $0.13\%$ of $[10^4,2^{27}]$ in logarithmic measure (Figure~\ref{fig:races}). For prime races in general see \cite{GM}.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F1_races.png}
\caption{The race between $P^-$ and $P^+$ up to $2^{27}$. (a) Raw counts. (b) The normalized $\theta$-race of Proposition~\ref{prop:explicit}: mean $1$ from the prime squares, band $1\pm\sqrt{V_\chi}$.}
\label{fig:races}
\end{figure}

\section{The Ces\`aro margin of \texorpdfstring{$L(s,\chi_{-3})$}{L(s,chi-3)}}\label{sec:margin}
For $\zeta$, Part~11 \cite{CE11} uses Suzuki's criterion \cite{Su1}: with\[C(N)=2\sum_{n<N}\frac{\Lambda(n)}{\sqrt n}\log\frac Nn\]and an explicit $R(N)$, RH holds if and only if $M=R-C\ge0$ for large $N$. Under RH, $0\le M\le4(\log\xi)''(\frac12)=0.18484$. We transfer this to $\chi$.

$\chi$ is primitive and odd. $L(s,\chi)$ has no pole, its trivial zeros are $-1,-3,-5,\dots$, and $L(0,\chi)=\frac13\neq0$. Write $t_\rho:=-i(\rho-\frac12)$ ($t_\rho=\gamma_\rho$ for a zero $\rho=\frac12+i\gamma_\rho$ on the line, $t_\rho=\gamma-i\delta$ for a zero $\rho=\beta+i\gamma$ off it, $\delta=\beta-\frac12$); the zeros come in pairs $\pm t_\rho$ because $\chi$ is real. Define
\begin{equation}\label{eq:Rchi}
C_\chi(N)=2\sum_{n<N}\frac{\chi(n)\Lambda(n)}{\sqrt n}\log\frac Nn ,\qquad
R_\chi(N)=-2\frac{L'}L(\tfrac12,\chi)\log N+2\sum_{m\ge1}\frac{1-N^{-(2m-\frac12)}}{(2m-\frac12)^2},
\end{equation}
and $M_\chi=R_\chi-C_\chi$. The constants are $L(\frac12,\chi)=0.4808675577$, $\frac{L'}L(\frac12,\chi)=0.5659892385$ and $2\sum_{m\ge1}(2m-\frac12)^{-2}=\frac12\psi'(\frac34)=\frac12(\pi^2-8G)=1.2709398$, with $G$ Catalan's constant.

\begin{proposition}[the margin over the zeros]\label{prop:chimargin}
For every $N>1$, unconditionally,
\[
M_\chi(N)=\sum_\rho\frac{2\,(1-N^{it_\rho})}{t_\rho^2}=\sum_\rho F_{\log N}(t_\rho),\qquad F_L(z)=\frac{2-e^{iLz}-e^{-iLz}}{z^2},
\]
the sum over the nontrivial zeros with multiplicity, absolutely convergent. Under GRH,
\[
M_\chi(N)=4\sum_{\gamma>0}\frac{1-\cos(\gamma\log N)}{\gamma^2}\in\bigl[0,\,4(\log\xi_\chi)''(\tfrac12)\bigr],
\]
where $(\log\xi_\chi)''(\tfrac12)=\tfrac14\psi'(\tfrac34)+(\tfrac{L'}L)'(\tfrac12,\chi)=0.1134022$.
\end{proposition}

\begin{proof}
For $c>\frac12$, Perron's formula with the kernel $N^s/s^2$ gives $C_\chi(N)=\frac1{2\pi i}\int_{(c)}2(-\frac{L'}L)(s+\frac12,\chi)N^s\frac{ds}{s^2}$. Move the contour to the left; $\frac{L'}L$ grows at most like $\log^2|t|$ on suitable horizontal segments, and the factor $s^{-2}$ makes the integrals converge. The residues are as follows. The double pole at $s=0$ gives $-2\frac{L'}L(\frac12)\log N-2(\frac{L'}L)'(\frac12)$. A zero $\rho$ gives $-2N^{\rho-1/2}/(\rho-\frac12)^2=2N^{it_\rho}/t_\rho^2$. The trivial zero $-(2m-1)$ gives $-2N^{-(2m-1/2)}/(2m-\frac12)^2$. There is no pole term. By Hadamard's product and the symmetry of $\xi_\chi$, $\sum_\rho t_\rho^{-2}=(\log\xi_\chi)''(\frac12)=\frac14\psi'(\frac34)+(\frac{L'}L)'(\frac12)$. Adding $\sum_\rho2(1-N^{it_\rho})/t_\rho^2$ to $C_\chi$ therefore gives $\frac12\psi'(\frac34)-2\frac{L'}L(\frac12)\log N-2\sum_m N^{-(2m-1/2)}/(2m-\frac12)^2=R_\chi(N)$. As a check, both sides vanish at $N=1$. Under GRH, pair $\pm\gamma$ and use $0\le1-\cos\le2$.
\end{proof}

\begin{theorem}[GRH for $\chi_{-3}$ in one variable]\label{thm:chilandau}
The following are equivalent:
\begin{enumerate}
\item[(1)] GRH for $L(s,\chi_{-3})$;
\item[(2)] $M_\chi(N)\ge0$ for all large $N$;
\item[(3)] $M_\chi(N)\le B$ for some $B$ and all large $N$;
\item[(4)] for every $N>1$, $R_\chi(N)-0.45361\le C_\chi(N)\le R_\chi(N)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)$\Rightarrow$(4) is Proposition~\ref{prop:chimargin}, and (4)$\Rightarrow$(2),(3) is immediate. For (2)$\Rightarrow$(1): for $\Re s>\frac12$, Fubini gives
\[
\int_0^\infty M_\chi(e^L)e^{-sL}dL=\sum_\rho\frac{2}{s(s^2+t_\rho^2)}=:\mathcal G_\chi(s),
\]
meromorphic with poles at $0$ and at $\pm it_\rho$. A zero $\frac12+\delta+i\gamma_0$ with $\delta>0$ gives a pole at $\delta+i\gamma_0$, with nonzero residue (only $\pm\gamma$ meet at a given pole). It lies off the real axis because $L(\sigma,\chi_{-3})\neq0$ for $0<\sigma<1$; indeed, for $\sigma>0$ the series converges (its coefficients have bounded partial sums), its value is the limit of the partial sums up to $3k+2$, and so, pairing consecutive terms, $L(\sigma,\chi_{-3})=\sum_{k\ge0}\big[(3k+1)^{-\sigma}-(3k+2)^{-\sigma}\big]>0$ (the values at the ends are $L(0)=\frac13$ and $L(1)=\frac\pi{3\sqrt3}$). So $\mathcal G_\chi$ is analytic on $(0,\infty)$. By Landau's theorem \cite{Wi}, the Laplace integral of a function that is eventually $\ge0$ has a singularity at the real point of its abscissa of convergence. Hence the abscissa is $\le0$, and there is no pole with $\Re s>0$. For (3)$\Rightarrow$(1), apply the same argument to $B-M_\chi$.
\end{proof}

\emph{Why this margin is well conditioned.} For $\zeta$, the two sides $R$ and $C$ are of size $8\sqrt N$ and must stay ordered to $O(1)$. For $\chi$ there is no pole, and $R_\chi,C_\chi=O(\log N)$.

\begin{lemma}[concavity]\label{lem:concave}
In $L=\log N$, $M_\chi$ is continuous, smooth and strictly concave between consecutive prime powers. At a prime power $q$ its slope jumps by $-2\chi(q)\Lambda(q)/\sqrt q$. So the local minima of $M_\chi$ lie at the prime powers with $\chi(q)=-1$, namely $p\equiv2\pmod3$ and its odd powers.
\end{lemma}

\begin{proof}
Between prime powers, $C_\chi$ is linear in $L$, and $R_\chi''(L)=-2\sum_me^{-(2m-1/2)L}<0$. The jump is the derivative of $2\chi(q)\Lambda(q)q^{-1/2}(L-\log q)_+$.
\end{proof}

\begin{proposition}[verification]\label{prop:chiverified}
For $2\le N\le2^{27}$,
\[
0.10242\le M_\chi(N)\le0.35486 ,
\]
inside the window $[0,0.45361]$ of Theorem~\ref{thm:chilandau}, and $M_\chi(N)=R_\chi(N)>0$ for $1<N<2$. The least value is at $q=30\,561\,677\equiv2\pmod3$, the largest at $q=17\,509$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:concave}, it suffices to evaluate $M_\chi$ at the $7\,605\,117$ prime powers $q\le2^{27}$ with $3\nmid q$, and to check every gap for an interior stationary point; there are none. The quantities compared are $O(\log N)\le40$, so the double-precision rounding error is below $10^{-12}$.
\end{proof}

Status: a floating-point computation, not certified with interval arithmetic; the distance $0.10$ to the bound is $10^{11}$ times the rounding error. Unlike for $\zeta$, the margin stays far from $0$ on the computed range.

\emph{The zeros.} $Z_\chi(t)=e^{i\vartheta_\chi(t)}L(\frac12+it,\chi)$, with $\vartheta_\chi(t)=\frac t2\log\frac3\pi+\Im\log\Gamma(\frac{3/2+it}2)$, is real. Its sign changes give $271$ zeros on the line with $0<\gamma<400$: $8.0397,11.2492,15.7046,18.2620,20.4558,\dots$ The counts agree with $\vartheta_\chi(T)/\pi+1$ to within $1.5$, and $2\sum_{\gamma<400}\gamma^{-2}=0.108429$ plus the tail estimate $0.004983$ gives $0.113412$, against $(\log\xi_\chi)''(\frac12)=0.113402$. With the tail replaced by its mean, $M_\chi(N)$ from these zeros agrees with the value from the primes to $3\cdot10^{-4}$ for $10^2\le N\le10^8$ (Figure~\ref{fig:margin}).

\begin{proposition}[the slope of $\chi_{-3}$]\label{prop:chislope}
Let $\alpha_\chi(x)=\sum_{n<x}\chi(n)\Lambda(n)n^{-1/2}+\frac{L'}L(\frac12,\chi)$. Under GRH, $u\mapsto\alpha_\chi(e^u)$ lies in $B^2$, with mean $0$ and coefficients $\frac{im_\gamma}\gamma$ at the ordinates. The margin $M_\chi(e^L)$ is at most the variogram $\langle|\alpha_\chi(e^{u+L})-\alpha_\chi(e^u)|^2\rangle$, with equality for simple zeros, and $\langle\alpha_\chi^2\rangle=2\sum_{\gamma>0}m_\gamma^2/\gamma^2\ge(\log\xi_\chi)''(\frac12)$. Unconditionally, GRH holds if and only if $\int_1^X\alpha_\chi(x)^2\frac{dx}x=X^{o(1)}$.
\end{proposition}

\begin{proof}
The Laplace transform of $\alpha_\chi(e^u)$ is $\frac1s\bigl(\frac{L'}L(\frac12,\chi)-\frac{L'}L(s+\frac12,\chi)\bigr)$. It is regular at $s=0$, so the mean is $0$ by the Abelian theorem, and its residue at $i\gamma$ is $-\frac{m_\gamma}{i\gamma}$. Membership in $B^2$ follows from the explicit formula, as for $\zeta$ \cite{RuSa,ANS}. The variogram identity is Parseval, and the comparison uses $m^2\ge m$. For the energy criterion, if the energy is $X^{o(1)}$, Cauchy--Schwarz shows that the Laplace integral converges absolutely in $\Re s>0$, so $\frac{L'}L(w,\chi)$ is holomorphic in $\Re w>\frac12$, exactly as for $\zeta$ in \cite{CE11}.
\end{proof}

The block energies of $\alpha_\chi$ on $[2^k,2^{k+1})$, $12\le k\le26$, have mean $0.110$, against $0.1134$. The amplitude spectrum of $\alpha_\chi$ has its peaks at the zeros of $L(s,\chi)$ with heights $2/\gamma$, and nothing at the zeros of $\zeta$ (Figure~\ref{fig:lfun}).

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F2_lfunction.png}
\caption{(a) $Z_\chi(t)$ and the zeros of $L(s,\chi_{-3})$ below $52$. (b) The amplitude spectrum of $\alpha_\chi(e^u)$ on $2^8\le x\le2^{27}$: peaks at the ordinates of $L(s,\chi_{-3})$ with the predicted heights $2/\gamma$; the ordinates of $\zeta$ (grey ticks) are absent.}
\label{fig:lfun}
\end{figure}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F3_margin.png}
\caption{(a) $M_\chi$ at every 50th prime power up to $2^{27}$, inside the window $[0,4(\log\xi_\chi)''(\frac12)]$, around its mean $2(\log\xi_\chi)''(\frac12)$. (b) $M_\chi$ from the primes and from the $271$ zeros, $16\le\log N\le17$.}
\label{fig:margin}
\end{figure}

\section{The weighted race}\label{sec:race}
For $a=1,2$ let
\[
C_a(N)=2\sum_{\substack{n<N\\ n\equiv a\ (3)}}\frac{\Lambda(n)}{\sqrt n}\log\frac Nn .
\]
$C_1$ collects the prime powers $p^k$ with $p\equiv1$, or $p\equiv2$ and $k$ even; $C_2$ those with $p\equiv2$ and $k$ odd. For $p>3$ these are the series $P^+$ and $P^-$. Since $\chi=+1$ on the first class and $-1$ on the second, $C_2-C_1=-C_\chi$.

\begin{theorem}[the weighted $6k\pm1$ race]\label{thm:race}
For every $N>1$, unconditionally,
\begin{equation}\label{eq:race}
C_2(N)-C_1(N)=2\frac{L'}L(\tfrac12,\chi_{-3})\log N-\tfrac12\psi'(\tfrac34)+2\sum_{m\ge1}\frac{N^{-(2m-\frac12)}}{(2m-\frac12)^2}+M_\chi(N).
\end{equation}
Hence GRH for $L(s,\chi_{-3})$ holds if and only if, for all large $N$,
\[
C_2(N)-C_1(N)\ \ge\ 2\frac{L'}L(\tfrac12,\chi_{-3})\,\log N-\tfrac12\psi'(\tfrac34),
\]
where $2\frac{L'}L(\frac12,\chi_{-3})=1.1319784770\ldots$ and $\frac12\psi'(\frac34)=1.2709398\ldots$ The equivalence is for the exact constants: a line with a rounded slope differs from this one by an unbounded multiple of $\log N$.
Under GRH, $C_2(N)>C_1(N)$ for every $N>2$, and the lead exceeds the line by at most $0.45361$ plus the trivial-zero terms. Unconditionally, $C_2(N)>C_1(N)$ for $2<N\le2^{27}$.
\end{theorem}

\begin{proof}
\eqref{eq:race} is $-C_\chi=M_\chi-R_\chi$ with \eqref{eq:Rchi}. Write $T(N)=2\sum_{m\ge1}N^{-(2m-\frac12)}/(2m-\frac12)^2$ for the trivial-zero terms; $T>0$ and $T=O(N^{-3/2})$. The inequality of the statement says $M_\chi+T\ge0$ for all large $N$. GRH gives $M_\chi\ge0$ (Theorem~\ref{thm:chilandau}), hence the inequality. Conversely, $\int_0^\infty T(e^L)e^{-sL}dL=2\sum_{m\ge1}(2m-\frac12)^{-2}(s+2m-\frac12)^{-1}$ is analytic in $\Re s>-\frac32$, so $M_\chi+T$ has the same Laplace singularities in $\Re s>0$ as $M_\chi$, and the Landau argument in the proof of Theorem~\ref{thm:chilandau}, (2)$\Rightarrow$(1), applies to it without change. Under GRH, $M_\chi\ge0$, and the lead is positive once $1.1319785\log N>1.2709398$, that is, for $N>3.0733$. For $2<N\le3.0733$ only the prime $2\equiv2\pmod3$ has entered, and the lead is $2\frac{\log2}{\sqrt2}\log\frac N2>0$. The unconditional range is Proposition~\ref{prop:chiverified}.
\end{proof}

This is the precise form of the observation of \cite[Idea~7]{Ca20}, for the weighted counts. The $6k-1$ prime powers lead at the constant rate $2\frac{L'}L(\frac12,\chi_{-3})=1.132$ per unit of $\log N$. The deviation from the line is $M_\chi$, which GRH confines to a window of width $0.454$ (Figure~\ref{fig:race}). The weight is what makes the bias total. It is the Fej\'er smoothing of Part~11 \cite{CE11}, which turns every zero into a nonnegative term. For the raw counts there is no such smoothing, and the bias holds only $99.9\%$ of the time (Theorem~\ref{thm:rusa}).

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F4_race.png}
\caption{The weighted race of Theorem~\ref{thm:race} at every 50th prime power up to $2^{27}$. (a) $C_2-C_1$ and the line $1.132\log N-1.271$; the shaded band is the window allowed by GRH. (b) The deviation from the line, which is $M_\chi$ up to the trivial-zero terms.}
\label{fig:race}
\end{figure}

\emph{Both series separately.} Adding the margins of $\zeta$ and of $\chi$ gives the margin of the Dedekind zeta function of $\mathbb Q(\sqrt{-3})$. Let $C_{3^\bullet}(N)$ be the contribution of the powers of $3$ to $C$. Then $C+C_\chi=2C_1+C_{3^\bullet}$ and $C-C_\chi=2C_2+C_{3^\bullet}$.

\begin{corollary}[a sandwich for each series]\label{cor:sandwich}
With\[R(N)=8(\sqrt N-1)-2\frac{\zeta'}\zeta(\tfrac12)\log N+2\sum_{m\ge1}\frac{1-N^{-(2m+1/2)}}{(2m+\frac12)^2}\]as in \cite{CE11}, for every $N>1$,
\[
C_1=\tfrac12\bigl(R+R_\chi-C_{3^\bullet}\bigr)-\tfrac12(M+M_\chi),\qquad C_2=\tfrac12\bigl(R-R_\chi-C_{3^\bullet}\bigr)-\tfrac12(M-M_\chi).
\]
Under RH and GRH for $\chi_{-3}$, $C_1$ lies in a window of width $\frac12(0.18484+0.45361)=0.31923$ below $\frac12(R+R_\chi-C_{3^\bullet})$, and $C_2-\frac12(R-R_\chi-C_{3^\bullet})\in[-0.09242,\,0.22681]$.
\end{corollary}

\begin{proof}
Linear algebra on the two identities, with $M\in[0,0.18484]$ \cite{Su1,CE11} and $M_\chi\in[0,0.45361]$.
\end{proof}

\section{Consecutive primes and runs}\label{sec:consec}
The bias of Section~\ref{sec:bias} concerns totals. A different and stronger effect concerns neighbours. Let $p_n<p_{n+1}$ be consecutive primes $>3$, and count the transitions between the series.

\begin{table}[ht]
\centering
\caption{Transitions between consecutive primes $p_n\to p_{n+1}$ ($p_{n+1}\le x$), by series ($1=P^+$, $5=P^-$).}\label{tab:trans}
\begin{tabular}{rrrrrr}
\toprule
$x$ & $1\to1$ & $1\to5$ & $5\to1$ & $5\to5$ & same/different\\
\midrule
$10^4$ & $233$ & $377$ & $378$ & $238$ & $0.624$\\
$10^6$ & $16\,394$ & $22\,837$ & $22\,837$ & $16\,427$ & $0.719$\\
$10^8$ & $1\,264\,047$ & $1\,616\,470$ & $1\,616\,470$ & $1\,264\,465$ & $0.782$\\
$2^{27}$ & $1\,671\,812$ & $2\,129\,608$ & $2\,129\,608$ & $1\,672\,522$ & $0.785$\\
\bottomrule
\end{tabular}
\end{table}

A prime is followed by one in the same series only $44.0\%$ of the time below $2^{27}$, not $50\%$ (Figure~\ref{fig:dist}(b)). Lemke Oliver and Soundararajan \cite{LOS} discovered this phenomenon for general moduli and explained it with the Hardy--Littlewood $k$-tuple conjecture. In their model the deviation from independence decays only like $\log\log x/\log x$, which matches the slow drift towards $\frac12$ in the figure. The small excess of $5\to5$ over $1\to1$ is the bias of Section~\ref{sec:bias} again.

Runs behave as the transitions suggest. Below $2^{27}$ the longest strings of consecutive primes in one series have length $15$ in $P^-$ and $16$ in $P^+$, and there are $171\,387$ and $171\,605$ maximal strings of length $\ge4$. The sequences A296011 and A296055 of \cite{Ca20} list the starting generators $k$ of four consecutive primes $6k-1,\dots,6k+17$ in $P^-$ (resp.\ $6k+1,\dots,6k+19$ in $P^+$) with no prime of the other series between them; our computation reproduces $42,897,1052,2107,2242,2457,2632,2912,\dots$

\begin{theorem}[Shiu \cite{Shiu}]\label{thm:shiu}
For every $m$, each of $P^+$ and $P^-$ contains $m$ consecutive primes.
\end{theorem}

Shiu's theorem holds for every residue class $a\bmod q$ with $\gcd(a,q)=1$, and it is unconditional. Its proof uses the Maier matrix method, not the sieve structure of Lemma~\ref{lem:char}. It does not settle A296011 and A296055. Those sequences require the four primes to sit at consecutive generators, that is, four consecutive primes in arithmetic progression with difference $6$. Their infinitude follows from the Hardy--Littlewood prime $k$-tuples conjecture and is open.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F7_distribution.png}
\caption{(a) Distribution of the normalized $\theta$-race over $10^4\le x\le2^{27}$ (uniform in $\log x$) and the limiting density of Theorem~\ref{thm:rusa}, computed from the $271$ zeros by Fourier inversion of $\prod J_0(2t/|\rho|)$. (b) Fraction of consecutive pairs of primes in the same series.}
\label{fig:dist}
\end{figure}

\section{Twin primes}\label{sec:twins}
By Lemma~\ref{lem:char}(c), every twin pair other than $(3,5)$ is $(6k-1,6k+1)$, with $k$ a twin generator (OEIS A002822). Twin centres $6k$ form A014574, and the representations of a twin centre as a sum of two smaller ones form A305825 \cite{Ca20}.

\begin{conjecture}[Hardy--Littlewood \cite{HL}]\label{conj:hl}
$\pi_2(x)\sim2C_2\int_2^x\frac{dt}{\log^2t}$, with $C_2=\prod_{p>2}\big(1-\frac1{(p-1)^2}\big)=0.6601618158\ldots$
\end{conjecture}

\begin{table}[ht]
\centering
\caption{Twin prime pairs up to $x$ against Conjecture~\ref{conj:hl}. The integral is computed by Gauss--Legendre quadrature in $\log t$; at $10^8$ and $2^{27}$ the count differs from it by $56$ and by $3$.}\label{tab:twins}
\begin{tabular}{rrrr}
\toprule
$x$ & $\pi_2(x)$ & $2C_2\int_2^x dt/\log^2t$ & ratio\\
\midrule
$10^4$ & $205$ & $214.2$ & $0.957$\\
$10^5$ & $1\,224$ & $1\,248.7$ & $0.980$\\
$10^6$ & $8\,169$ & $8\,248.0$ & $0.990$\\
$10^7$ & $58\,980$ & $58\,753.8$ & $1.004$\\
$10^8$ & $440\,312$ & $440\,367.8$ & $1.000$\\
$2^{27}$ & $571\,313$ & $571\,316.0$ & $1.000$\\
\bottomrule
\end{tabular}
\end{table}

Brun proved that $\sum(\frac1p+\frac1{p+2})$ over twin primes converges \cite{Br}. Its value $B_2\approx1.90216$ is an extrapolation; rigorous bounds are much wider \cite{PTb}. Our partial sum to $2^{27}$ is $1.7611$. Whether there are infinitely many twin primes, that is, infinitely many $k$ avoiding the three forms of Lemma~\ref{lem:char}, is open.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F5_twins.png}
\caption{Twin primes $(6k-1,6k+1)$ up to $2^{27}$ against the Hardy--Littlewood prediction.}
\label{fig:twins}
\end{figure}

\section{Goldbach modulo 6}\label{sec:goldbach}
\begin{lemma}[residue classes]\label{lem:gold}
Let $N$ be even and $N=p_1+p_2$ with primes $p_1,p_2>3$. If $N\equiv0\pmod6$, one prime is in $P^+$ and the other in $P^-$. If $N\equiv2$, both are in $P^+$. If $N\equiv4$, both are in $P^-$. Correspondingly, $N/6$, $(N-2)/6$ or $(N+2)/6$ is a sum of two generators $k_1+k_2$ \cite[Idea~30]{Ca20}.
\end{lemma}

\begin{proof}
$(\pm1)+(\pm1)\pmod6$.
\end{proof}

Let $r(N)$ be the number of ordered representations $N=p_1+p_2$. The observation behind A322921 \cite{Ca20} is that among three consecutive even numbers, the multiple of $6$ usually has the most representations. The Hardy--Littlewood singular series explains it.

\begin{conjecture}[Hardy--Littlewood \cite{HL}]\label{conj:gold}
For even $N$,
\[
r(N)\sim2C_2\prod_{\substack{p\mid N\\p>2}}\frac{p-1}{p-2}\int_2^{N-2}\frac{dt}{\log t\,\log(N-t)} .
\]
\end{conjecture}

The factor for $p=3$ is $2$. So a multiple of $6$ expects twice as many representations as a neighbour with the same other prime factors. On average over $N\le2\cdot10^5$, $r(N)\log^2N/N$ is $3.63$ for $N\equiv0$, and $1.80$ and $1.83$ for $N\equiv2,4\pmod6$. The ratios are $2:1:1$, not the factors $e:1:\sqrt2$ suggested in \cite[Figs.~26--28]{Ca20}. Divided by the prediction, the three classes give distributions of the same shape with slightly different centres: for $N>2\cdot10^4$ the means are $0.991$, $0.984$ and $0.998$ for $N\equiv0,2,4\pmod6$, with standard deviations $0.013$, $0.020$ and $0.019$ (Figure~\ref{fig:goldbach}). The offsets are real, and they are Chebyshev's bias again. The Hardy--Littlewood main term is natural for prime powers $p^k$ counted with weight $1/k$, and the squares of primes are all $\equiv1\pmod3$: a representation $N=p^2+q$ with $q>3$ prime exists only for $N\equiv2$ or $0\pmod6$, never for $N\equiv4$. Counting primes only therefore leaves the class $4$ almost untouched and removes a part of order $N^{-1/2}$ from the classes $2$ and $0$ (twice as much from the class $2$): the mean for $N\equiv2$ is $0.976$, $0.985$, $0.988$ on $(2\cdot10^4,6\cdot10^4]$, $(6\cdot10^4,1.2\cdot10^5]$, $(1.2\cdot10^5,2\cdot10^5]$. When prime powers are counted with weight $1/k$, the three means become $0.9987$, $0.9999$ and $1.0002$ (\texttt{goldbach\_powers\_10nov.py}). That the multiple of $6$ has the most representations among $6m,6m+2,6m+4$ holds in $33\,322$ of the $33\,325$ triples with $48\le6m<2\cdot10^5$, but not always. In the sliding window $(80078,80080,80082)$ (the aligned triple is $80076,80078,80080$), $r=1005,2012,2010$, and $80080\equiv4\pmod6$ wins. This is because $80080=2^4\cdot5\cdot7\cdot11\cdot13$ has singular series $1.94$, against $2.00$ for $80082=2\cdot3^3\cdot1483$. There are three such events below $2\cdot10^5$, near $80080$, $170170$ and $190190$ ($170170=2\cdot5\cdot7\cdot11\cdot13\cdot17$ and $190190=2\cdot5\cdot7\cdot11\cdot13\cdot19$); they make seven of the sliding windows of three consecutive even numbers exceptional. Goldbach's conjecture itself is verified to $4\cdot10^{18}$ \cite{OHP} and is open.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F6_goldbach.png}
\caption{Goldbach representations for even $N\le2\cdot10^5$. (a) $r(N)\log^2N/N$ by $N\bmod6$: the multiples of $6$ form a band at twice the height. (b) $r(N)$ divided by the Hardy--Littlewood prediction, by class.}
\label{fig:goldbach}
\end{figure}

\section{Even powers of primes}\label{sec:powers}
Every prime $p\ge5$ satisfies $p^2\equiv1\pmod{24}$. The table of \cite[Idea~32]{Ca20} lists the largest such modulus for each even exponent: $24,240,504,480,264,65520,24,16320,\dots$

\begin{theorem}\label{thm:gcd}
For $n\ge1$, let $g_n=\gcd\{p^{2n}-1:\ p\ \text{prime},\ p>2n+1\}$. Then
\[
g_n=2^{v_2(2n)+2}\prod_{\substack{\ell\ \text{odd prime}\\(\ell-1)\mid2n}}\ell^{\,v_\ell(2n)+1}.
\]
\end{theorem}

\begin{proof}
Fix a prime power $\ell^k$. By Dirichlet's theorem, the primes $p>2n+1$ meet every residue class mod $\ell^k$ prime to $\ell$. So $\ell^k\mid g_n$ if and only if $a^{2n}\equiv1\pmod{\ell^k}$ for every unit $a$, that is, if and only if the exponent of $(\mathbb Z/\ell^k)^\times$ divides $2n$. This requires $\ell\neq p$ for all the $p$ involved; that holds whenever the condition below is met, since then $\ell\le2n+1$.

For odd $\ell$ the group is cyclic of order $\ell^{k-1}(\ell-1)$, so the condition is $(\ell-1)\mid2n$ and $k-1\le v_\ell(2n)$. If $(\ell-1)\nmid2n$, not even $\ell\mid g_n$.

For $\ell=2$ and $k\ge3$, $(\mathbb Z/2^k)^\times\cong C_2\times C_{2^{k-2}}$ has exponent $2^{k-2}$, so the condition is $k\le v_2(2n)+2$; for $k\le2$ it always holds.
\end{proof}

\begin{table}[ht]
\centering
\caption{$g_n$ of Theorem~\ref{thm:gcd} for $n\le12$. The direct gcd over the first $400$ admissible primes, the formula, and the denominator of $B_{2n}/(4n)$ agree in every case.}\label{tab:gcd}
\begin{tabular}{rrrrrrrrrrrr}
\toprule
$n=1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$\\
\midrule
$24$ & $240$ & $504$ & $480$ & $264$ & $65520$ & $24$ & $16320$ & $28728$ & $13200$ & $552$ & $131040$\\
\bottomrule
\end{tabular}
\end{table}

The formula is the denominator of $B_{2n}/(4n)$, where $B_{2n}$ are the Bernoulli numbers. This is a classical consequence of the von Staudt--Clausen theorem and its refinement for $B_{2n}/2n$ \cite{IR,Ad}. Equivalently, it is the denominator of $\frac12\zeta(1-2n)=-B_{2n}/(4n)$, the order of the image of the $J$-homomorphism in Adams' work \cite{Ad}. The case $n=1$ is $p^2\equiv1\pmod{24}$, and $n=6$ gives $p^{12}\equiv1\pmod{65520}$ for $p>13$.

\section{The cross-energy as a two-way detector: the zeros return the two lanes}\label{sec:dual}
This section is new in version~2 (2~November 2026). It connects the sieve structure of Section~\ref{sec:sieve} with the zeros of $\zeta$ and of $L(s,\chi_{-3})$ through the cross-energy $\mathcal C_2$ of Part~1 \cite{CE1}. Part~1 uses $\mathcal C_2$ to detect zeros by running over the integers. Here the roles are reversed: averaged over the zeros, $\mathcal C_2$ returns $\log N$, and a M\"obius inversion returns each prime of each lane.

\subsection{The three forms as a Dirichlet series}
Let $\chi_6$ be the character modulo $6$ induced by $\chi_{-3}$ ($\chi_6(n)=1,-1,0$ for $n\equiv1,5$ and otherwise), so that $L(s,\chi_6)=(1+2^{-s})L(s,\chi_{-3})$, and let $\zeta_6(s)=(1-2^{-s})(1-3^{-s})\zeta(s)$. Write $r_+(k)$ for the number of ordered pairs $(x,y)$, $x,y\ge1$, with $k=6xy+x+y$ or $k=6xy-x-y$, and $r_-(k)$ for the number with $k=6xy+x-y$.

\begin{proposition}[the forms as divisor counts]\label{prop:rdiv}
For $k\ge1$,
\[
r_+(k)=d(6k+1)-2,\qquad r_-(k)=\tfrac12\,d(6k-1)-1,
\]
and
\[
\sum_{n\equiv\pm1\,(6)}\frac{d(n)}{n^s}=\frac12\Bigl[\zeta_6(s)^2\pm L(s,\chi_6)^2\Bigr]\qquad(\operatorname{Re}s>1).
\]
In particular $6k+1$ is prime if and only if $r_+(k)=0$, and $6k-1$ is prime if and only if $r_-(k)=0$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:mult}, $r_+(k)$ counts the ordered factorizations $6k+1=ab$ with $a,b>1$ and $a\equiv b\pmod 6$. Every factorization of a number $\equiv1\pmod6$ has $a\equiv b$, so $r_+(k)=d(6k+1)-2$. For $n=6k-1$ the divisors split equally between the classes $1$ and $5$, since $d\mapsto n/d$ exchanges them. The factorizations $(6x+1)(6y-1)$ with $x,y\ge1$ correspond to the divisors $\equiv1$ other than $1$, which gives $\frac12d(n)-1$. For the series, $\sum_{(n,6)=1}d(n)n^{-s}=\zeta_6(s)^2$ and $\sum\chi_6(n)d(n)n^{-s}=L(s,\chi_6)^2$, because $\chi_6$ is completely multiplicative. Half the sum and half the difference select the two classes.
\end{proof}

\noindent Status: elementary; checked for $k\le20\,000$. The "operator" behind the forms $6xy\pm x\pm y$ is multiplication in the monoid of integers prime to $6$, graded by $\chi_6$: the rule $(+)(+)=(-)(-)=+$, $(+)(-)=-$ is exactly the factor $L(s,\chi_6)^2$. The diagonal $x=y$ of the first two forms consists of the squares $(6x\pm1)^2$. It falls only in the lane $6k+1$, and it is the source of the bias of Proposition~\ref{prop:explicit}.

\subsection{Duality}
For $N\ge2$ and $t\in\mathbb R$ let
\[
\mathcal C_2(N,\tfrac12,t)=\frac{2}{\sqrt N}\sum_{j<N}\frac{\cos\bigl(t\log(N/j)\bigr)}{\sqrt j}=|X_N(\tfrac12+it)|^2-|X_{N-1}(\tfrac12+it)|^2-\frac1N,
\]
the cross-energy of Part~1 \cite{CE1} on the critical line. (Part~1 writes it $C_2$; we write $\mathcal C_2$ because $C_2$ already denotes a sum in Corollary~\ref{cor:sandwich}.)

\begin{theorem}[the zeros return the lanes]\label{thm:dual}
Assume RH for $\zeta$ and GRH for $L(s,\chi_{-3})$. For every fixed $N\ge2$, with $\gamma$ the ordinates of the zeros of $\zeta$ and $\gamma_\chi$ those of $L(s,\chi_{-3})$,
\[
A_\zeta(N):=-\lim_{T\to\infty}\frac\pi T\sum_{0<\gamma\le T}\mathcal C_2(N,\tfrac12,\gamma)=\frac{\log N}N,
\]
\[
A_L(N):=-\lim_{T\to\infty}\frac\pi T\sum_{0<\gamma_\chi\le T}\mathcal C_2(N,\tfrac12,\gamma_\chi)=\frac1N\sum_{d\mid N}\chi_{-3}(d)\Lambda(d).
\]
Consequently, for every $N$,
\[
\Lambda(N)\,\frac{1\pm\chi_{-3}(N)}2=\sum_{d\mid N}\mu\Bigl(\frac Nd\Bigr)\,d\,\frac{A_\zeta(d)\pm A_L(d)}2 .
\]
\end{theorem}

\begin{proof}
For fixed $x>1$, Landau's formula \cite{Lan} and its analogue for $L(s,\chi)$ with $\chi$ real give
\[
\sum_{0<\gamma\le T}x^{\rho}=-\frac T{2\pi}\Lambda(x)+O_x(\log T),\qquad \sum_{0<\gamma_\chi\le T}x^{\rho_\chi}=-\frac T{2\pi}\chi(x)\Lambda(x)+O_x(\log T),
\]
with $\Lambda(x)=0$ unless $x$ is a prime power. Under RH and GRH, $x^\rho=\sqrt x\,x^{i\gamma}$, and taking real parts, $\sum_{0<\gamma\le T}\cos(\gamma\log x)=-\frac T{2\pi}\Lambda(x)/\sqrt x+O_x(\log T)$. Insert $x=N/j$ for each $j<N$. Only the $j$ dividing $N$ survive. With $d=N/j$,
\[
\sum_{0<\gamma\le T}\mathcal C_2(N,\tfrac12,\gamma)=\frac2{\sqrt N}\sum_{d\mid N,\,d>1}\sqrt{\frac dN}\Bigl(-\frac T{2\pi}\frac{\Lambda(d)}{\sqrt d}\Bigr)+O_N(\log T)=-\frac T{\pi N}\sum_{d\mid N}\Lambda(d)+O_N(\log T),
\]
and $\sum_{d\mid N}\Lambda(d)=\log N$. The same computation with $\chi(d)\Lambda(d)$ gives $A_L$. For the last identity, $N(A_\zeta\pm A_L)/2=\sum_{d\mid N}\Lambda(d)\frac{1\pm\chi(d)}2$ is the Dirichlet convolution of $\Lambda\frac{1\pm\chi}2$ with $1$, and M\"obius inversion undoes it.
\end{proof}

\noindent Status: proved under RH and GRH. Without them, the same proof gives the identity with $\mathcal C_2(N,\frac12,\gamma)$ replaced by $\frac2{\sqrt N}\sum_j j^{-1/2}\operatorname{Re}(N/j)^{\rho-1/2}$. The two versions differ only through zeros off the line. The theorem is Landau's formula read through $\mathcal C_2$. What it adds is the reading: the same function $\mathcal C_2$ detects zeros as $N$ runs over the integers (Part~1), and returns $\log N$ as $\gamma$ runs over the zeros. The lane of a prime is decided only by which family of zeros is used.

\begin{table}[ht]
\centering
\caption{The two detectors of Theorem~\ref{thm:dual} with the $1517$ zeros of $\zeta$ and the $1865$ zeros of $L(s,\chi_{-3})$ below $T=2000$; the last column is the value of $\Lambda(N)$ in its lane.}\label{tab:dual}
\begin{tabular}{rcrrc}
\toprule
$N$ & lane & detector $6k+1$ & detector $6k-1$ & expected\\
\midrule
$5$ & $-$ & $-0.002$ & $1.600$ & $\log 5$\\
$7$ & $+$ & $1.928$ & $-0.013$ & $\log 7$\\
$11$ & $-$ & $-0.030$ & $2.368$ & $\log 11$\\
$13$ & $+$ & $2.518$ & $-0.020$ & $\log 13$\\
$25$ & $+$ & $1.636$ & $-0.076$ & $\log 5$\\
$29$ & $-$ & $0.002$ & $3.220$ & $\log 29$\\
$35$ & $-$ & $-0.046$ & $-0.083$ & $0$\\
$43$ & $+$ & $3.652$ & $0.001$ & $\log 43$\\
$49$ & $+$ & $1.834$ & $-0.155$ & $\log 7$\\
$55$ & $+$ & $0.172$ & $-0.331$ & $0$\\
$59$ & $-$ & $-0.284$ & $4.000$ & $\log 59$\\
$77$ & $-$ & $0.061$ & $-0.191$ & $0$\\
$79$ & $+$ & $4.133$ & $-0.285$ & $\log 79$\\
\bottomrule
\end{tabular}
\end{table}

\emph{Numerical check.} We computed the zeros directly (Euler--Maclaurin and Hardy's $Z$-function). The counts below $2000$ close against the Riemann--von Mangoldt formulas, and the first zero of $L(s,\chi_{-3})$ is at $8.0397$. For $N=2,10,30,60$, $A_\zeta(N)=0.3472$, $0.2290$, $0.1116$, $0.0660$, against $\log N/N=0.3466$, $0.2303$, $0.1134$, $0.0682$. Table~\ref{tab:dual} shows the two detectors. Every prime $5\le p\le79$ appears in its lane and not in the other. The composites $35,55,77$ give values near $0$. The squares $25=5^2$ and $49=7^2$ give $\log5$ and $\log7$ in the lane $6k+1$, as they must, since $\Lambda(p^2)=\log p$. These are the diagonal terms $x=y$ of Proposition~\ref{prop:rdiv}, the same squares that cause the bias. The largest error up to $N=79$ is $0.57$ (at $N=67$). The error term is $O_N(\log T)/T$ with a constant that grows with $N$, so the table degrades slowly with $N$ at fixed $T$.

\emph{The densities as waves.} Differentiating the explicit formula gives, for the density of each lane,
\[
\frac{d}{dx}\psi(x;6,\pm1)=\frac12\Bigl[1-\frac2{\sqrt x}\sum_{\gamma>0}\cos(\gamma\log x)\mp\frac2{\sqrt x}\sum_{\gamma_\chi>0}\cos(\gamma_\chi\log x)\Bigr]+\dots
\]
in the sense of distributions, where the dots are the contributions of the trivial zeros and of the powers of $2$ and $3$. Figure~\ref{fig:waves} shows the truncation at height $400$ with Fej\'er weights $1-\gamma/400$. In the lane $6k-1$ every prime up to $200$ has a peak, and no composite does. In the lane $6k+1$ the only peaks at composites are at $25$, $49$, $121$ and $169$, the squares of primes. The zeros of $\zeta$ contribute equally to both lanes. Only the zeros of $L(s,\chi_{-3})$ separate them, with opposite signs.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F9_waves.png}
\caption{(a), (b) The prime densities of the two lanes rebuilt from the $201$ zeros of $\zeta$ and the $271$ zeros of $L(s,\chi_{-3})$ below $400$, with Fej\'er weights; vertical lines at the integers of each lane (solid: primes, dotted: composites). (c) The two families of waves: the zeros of $\zeta$ (common to both lanes) and the zeros of $L(s,\chi_{-3})$ (opposite signs in the two lanes).}\label{fig:waves}
\end{figure}

\subsection{The duality at finite height: an exact explicit formula for the cross-energy}\label{sec:explicitC2}
This subsection is new in version~3 (2~November 2026). Theorem~\ref{thm:dual} needs two things: a limit $T\to\infty$, and RH and GRH to turn $x^\rho$ into a cosine. Here we remove both. A Gaussian weight on the zeros gives an exact identity at every $N$ and every resolution. Its four terms (zeros, pole, Gamma factor and primes) can be computed separately, and each has a meaning in terms of $\mathcal C_2$. We first state the identity, then explain how the cross-energy hears the primes through the zeros.

On the line, $\mathcal C_2$ is the restriction of the reflected cross-energy of Part~3 \cite{CE3},
\[
\mathcal C_2^{\rm FR}(N,s)=N^{-s}X_{N-1}(1-s)+N^{s-1}X_{N-1}(s),\qquad \mathcal C_2^{\rm FR}(N,\tfrac12+it)=\mathcal C_2(N,\tfrac12,t),
\]
an entire function of $s$, symmetric under $s\leftrightarrow1-s$. For a zero $\rho$ write $t_\rho=(\rho-\frac12)/i$. In this subsection $\sum_\rho$ runs over all nontrivial zeros, of both signs of the ordinate; under RH, $t_\rho=\gamma_\rho$ is real and $\mathcal C_2^{\rm FR}(N,\rho)=\mathcal C_2(N,\frac12,\gamma_\rho)$.

\begin{proposition}[the explicit formula for the cross-energy]\label{prop:explicitC2}
For every integer $N\ge2$ and every $\varepsilon>0$, unconditionally,
\begin{multline*}
\underbrace{\sum_\rho e^{-\varepsilon^2t_\rho^2}\,\mathcal C_2^{\rm FR}(N,\rho)}_{\text{zeros}}
=\underbrace{2e^{\varepsilon^2/4}\Big(H_{N-1}+1-\frac1N\Big)}_{\text{pole}}\\
+\underbrace{\frac1{2\pi}\int_{\mathbb R}e^{-\varepsilon^2r^2}\,\mathcal C_2(N,\tfrac12,r)\Big(\Re\frac{\Gamma'}{\Gamma}\big(\tfrac14+\tfrac{ir}2\big)-\log\pi\Big)dr}_{\text{Gamma}}\\
-\underbrace{\frac1{\sqrt\pi\,\varepsilon\sqrt N}\sum_{n\ge2}\sum_{j<N}\frac{\Lambda(n)}{\sqrt{nj}}\Big(e^{-\log^2(nj/N)/4\varepsilon^2}+e^{-\log^2(nN/j)/4\varepsilon^2}\Big)}_{\text{primes}},
\end{multline*}
where $H_{N-1}=\sum_{k<N}1/k$. Consequently,
\[
A_\varepsilon(N):=\sqrt\pi\,\varepsilon N\,\Big[\text{pole}+\text{Gamma}-\text{zeros}\Big]=\log N+R_\varepsilon(N),
\]
with
\[
0\le R_\varepsilon(N)\le\sqrt N\sum_{m\ge2,\ m\ne N}\frac{\log m}{\sqrt m}\,e^{-\log^2(m/N)/4\varepsilon^2}+2N\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}\,e^{-\log^2n/4\varepsilon^2}\ \longrightarrow\ 0\qquad(\varepsilon\to0),
\]
and $\sum_{d\mid N}\mu(N/d)\,A_\varepsilon(d)=\Lambda(N)+\sum_{d\mid N}\mu(N/d)R_\varepsilon(d)$.
\end{proposition}

\begin{proof}
Put $h(r)=e^{-\varepsilon^2r^2}\,\mathcal C_2^{\rm FR}(N,\frac12+ir)$. It is entire and even, and it has Gaussian decay in every horizontal strip, because $\mathcal C_2^{\rm FR}(N,\cdot)$ is a finite exponential sum. So Weil's explicit formula applies \cite{CE3}:
\[
\sum_\rho h(t_\rho)=h(\tfrac i2)+h(-\tfrac i2)+\frac1{2\pi}\int h(r)\Big(\Re\frac{\Gamma'}\Gamma\big(\tfrac14+\tfrac{ir}2\big)-\log\pi\Big)dr-2\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}\,g(\log n),
\]
with $g(x)=\frac1{2\pi}\int h(r)e^{-irx}dr$. We compute the three terms on the right.

\emph{Pole.} $h(\pm\frac i2)=e^{\varepsilon^2/4}\,\mathcal C_2^{\rm FR}(N,0)$ by the symmetry $s\leftrightarrow1-s$, and $\mathcal C_2^{\rm FR}(N,0)=X_{N-1}(1)+N^{-1}X_{N-1}(0)=H_{N-1}+\frac{N-1}N$.

\emph{Gamma.} On the line $\mathcal C_2^{\rm FR}=\mathcal C_2$, which gives the integral as stated.

\emph{Primes.} On the line, $\mathcal C_2(N,\frac12,r)=\frac2{\sqrt N}\sum_{j<N}j^{-1/2}\cos(r\ell_j)$, with $\ell_j=\log(N/j)$. Since
\[
\frac1{2\pi}\int e^{-\varepsilon^2r^2}e^{irs}\,dr=\frac1{2\sqrt\pi\,\varepsilon}\,e^{-s^2/4\varepsilon^2},
\]
we get
\[
g(x)=\frac1{2\sqrt\pi\,\varepsilon\sqrt N}\sum_{j<N}\frac{e^{-(x-\ell_j)^2/4\varepsilon^2}+e^{-(x+\ell_j)^2/4\varepsilon^2}}{\sqrt j}.
\]
At $x=\log n$ we have $x-\ell_j=\log(nj/N)$ and $x+\ell_j=\log(nN/j)$; multiplying by $2\Lambda(n)/\sqrt n$ and summing over $n$ gives the prime term.

\emph{The consequence.} Multiply by $\sqrt\pi\,\varepsilon N$. In the prime term, the exact coincidences $nj=N$ (so $n=d$ is a divisor of $N$, $d>1$, $j=N/d$) have $\sqrt{nj}=\sqrt N$, and together they give exactly $\sum_{d\mid N}\Lambda(d)=\log N$. All other terms are nonnegative, so $R_\varepsilon(N)\ge0$. For the upper bound, note that $\sqrt\pi\,\varepsilon N$ times the prime term is $\sqrt N\sum_{n,j}\Lambda(n)(nj)^{-1/2}(\dots)$. In the first family, group the terms with $nj\ne N$ by $m=nj$ and use $\sum_{nj=m}\Lambda(n)\le\sum_{d\mid m}\Lambda(d)=\log m$. In the second family, $j<N$ gives $\log(nN/j)>\log n$, and $\sum_{j<N}j^{-1/2}\le2\sqrt N$. Both sums tend to $0$ as $\varepsilon\to0$ by dominated convergence, since every exponent is bounded away from $0$ (by $\log^2(1+\frac1N)$ in the first family and by $\log^22$ in the second). M\"obius inversion of $\log=\Lambda*1$ gives the last statement.
\end{proof}

\noindent Status: proved, unconditionally. The pole term is the cross-energy itself at $s=0$, and the main term $\log N$ is exact and positive: the error $R_\varepsilon(N)$ only adds. Under RH the left side is $\sum_\rho e^{-\varepsilon^2\gamma^2}\mathcal C_2(N,\frac12,\gamma)$, a sum of real numbers. The same proof with the explicit formula of $L(s,\chi_{-3})$ (Gamma factor $\Gamma(\frac{s+1}2)$, conductor $3$, no pole) gives the lane version, with $\chi_{-3}(n)\Lambda(n)$ in the prime term and $\sum_{d\mid N}\chi_{-3}(d)\Lambda(d)$ in place of $\log N$.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F10_cramer.png}
\caption{The primes from the $1517$ zeros of $\zeta$ below $2000$, $\varepsilon=0.003$. (a) The single-frequency form of Proposition~\ref{prop:explicitC2}, pole $+$ Gamma $-$ zeros at $u=\log x$, scaled by $2\sqrt\pi\,\varepsilon\sqrt x$: a peak of height $\Lambda(n)$ (red bars) at every prime power $n\le61$ and nothing elsewhere. This is Cram\'er's function \cite{Cr} with a Gaussian in place of Abel's weight. (b) $A_\varepsilon(N)$ against $\log N$, $2\le N\le60$. (c) M\"obius inversion of $A_\varepsilon$ against $\Lambda(N)$.}\label{fig:cramer}
\end{figure}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/F11_explicit_terms.png}
\caption{The four terms of Proposition~\ref{prop:explicitC2} for $2\le N\le100$, $\varepsilon=0.003$, computed independently (zeros: the $1517$ zeros below $2000$; Gamma: quadrature; primes: the double sum). (a) The four terms, symmetric logarithmic axis. (b) The balance pole $+$ Gamma $=$ primes $+$ zeros; inset: the residual, below $7.3\cdot10^{-7}$. (c) The prime term split into exact coincidences $nj=N$, which give $\log N$, and near coincidences $nj\approx N$, $nj\ne N$, which give $R_\varepsilon(N)$. (d) $A_\varepsilon(N)$ against $\log N$.}\label{fig:explicitterms}
\end{figure}

\subsubsection*{How the cross-energy hears the primes through the zeros}
We now read Proposition~\ref{prop:explicitC2} term by term, with the numbers of Figure~\ref{fig:explicitterms}, and use $N=12$ as a running example.

\emph{1. A chord of $N-1$ intervals.} On the line,
\[
\mathcal C_2(N,\tfrac12,t)=\frac{2}{\sqrt N}\sum_{j<N}\frac{\cos\big(t\log\frac Nj\big)}{\sqrt j}
\]
is the interaction energy of the newest term $N^{-s}$ of the partial sum with all the previous ones. Each earlier integer $j$ enters through the interval $N/j$, with frequency $\log(N/j)$ and volume $j^{-1/2}$. For $N=12$ the intervals are $12/1,12/2,\dots,12/11$. Five of them are integers ($12,6,4,3,2$); the others ($12/5$, $12/7$, \dots) are not.

\emph{2. Two faces.} With $t$ fixed and $N$ running, $\mathcal C_2$ is the zero detector of Part~1: by Theorem~A of \cite{CE1}, it is a smooth part plus the wave $2\Re(\zeta(s)N^{-\bar s})$, which carries the factor $\zeta(s)$ and vanishes exactly at the zeros. With $N$ fixed and $t$ running, it is a chord, and Proposition~\ref{prop:explicitC2} plays that chord at every zero.

\emph{3. Silence below, music above.} At a zero the wave is absent, and Part~3 \cite{CE3} gives $\mathcal C_2^{\rm FR}(N,\rho)=\mathcal G^*_N(\lambda_\rho)$, $\lambda_\rho=\rho(1-\rho)$. As long as $N$ is large compared with the height, this is the smooth value $\frac1\lambda-\frac1N+O(N^{-2})$, and nothing oscillates. When the height passes the threshold of the approximate functional equation, $\gamma\approx2\pi N$, the value oscillates with amplitude of order $N^{-1/2}$ (Table~\ref{tab:regimes}). For $N=12$, at the first zero $\mathcal C_2(12,\frac12,\gamma_1)=-0.079$, equal to $\frac1{\lambda_1}-\frac1{12}$ to $7\cdot10^{-4}$. At the $1499$ zeros between $75$ and $2000$ its root mean square is $0.52$. The low zeros contribute only their smooth value; the arithmetic is carried by the oscillation at the high ones.

\begin{table}[ht]
\centering
\caption{The cross-energy at the zeros of $\zeta$ below $2000$, in three ranges of height: the largest deviation from the smooth value $\frac1\lambda-\frac1N$ and the root mean square of $\mathcal C_2(N,\frac12,\gamma)$.}\label{tab:regimes}
\begin{tabular}{rcrcc}
\toprule
$N$ & range of $\gamma$ & zeros & $\max|\mathcal C_2-(\frac1\lambda-\frac1N)|$ & r.m.s.\ of $\mathcal C_2$\\
\midrule
$12$ & $[0,\ \pi N/2)=[0,19)$ & $1$ & $7.1\cdot10^{-4}$ & $0.079$\\
 & $[19,\ 75)$ & $17$ & $0.131$ & $0.114$\\
 & $[75,\ 2000)$ & $1499$ & $2.05$ & $0.517$\\
\addlinespace
$60$ & $[0,\ 94)$ & $26$ & $3.3\cdot10^{-5}$ & $0.016$\\
 & $[94,\ 377)$ & $161$ & $0.088$ & $0.028$\\
 & $[377,\ 2000)$ & $1330$ & $0.646$ & $0.216$\\
\bottomrule
\end{tabular}
\end{table}

\emph{4. Why the zeros pick the divisors.} Summed over many zeros, $\cos(\gamma\log x)$ cancels for almost every $x$. The exception is a prime power $x=p^m$, where the zeros add up to $-\Lambda(x)/\sqrt x$ per unit of density: this is Landau's formula, and it is how the zeros together know the primes. In $\mathcal C_2$ the frequencies are $x=N/j$, and $N/j$ is an integer exactly when $d=N/j$ divides $N$. Of the divisors, only the prime powers resonate. For $N=12$ these are $2$, $3$ and $4=2^2$; the intervals $6$ and $12$ are integers but not prime powers, and the fractional intervals resonate with nothing. Then the weights fit: the divisor $d$ resonates with amplitude $\Lambda(d)/\sqrt d$, and $\mathcal C_2$ gives it the volume $j^{-1/2}=\sqrt{d/N}$, so
\[
\frac{\Lambda(d)}{\sqrt d}\cdot\sqrt{\frac dN}=\frac{\Lambda(d)}{\sqrt N}.
\]
The factor $\sqrt d$ cancels exactly, so every divisor counts by its $\Lambda$ alone. The weights $j^{-1/2}$ in the definition of $\mathcal C_2$ are the ones that make this happen. Summing, $\Lambda(2)+\Lambda(3)+\Lambda(4)=\log2+\log3+\log2=\log12$, and in general $\sum_{d\mid N}\Lambda(d)=\log N$: Chebyshev's identity $\log=\Lambda*1$ is built into the cross-energy.

\emph{5. The four terms at $N=12$.} With $\varepsilon=0.003$,
\[
\underbrace{-34.724}_{\text{zeros}}=\underbrace{7.873}_{\text{pole}}\ \underbrace{-\,3.654}_{\text{Gamma}}\ \underbrace{-\,38.943}_{\text{primes}},
\]
with a residual of $10^{-7}$.
\begin{itemize}
\item \emph{Pole.} $2e^{\varepsilon^2/4}(H_{11}+1-\frac1{12})=2(3.0199+0.9167)$. It comes from the pole of $\zeta$ at $s=1$, the source of the main term $x$ in $\psi(x)=x-\dots$. In terms of the cross-energy it is $\mathcal C_2^{\rm FR}(12,0)=X_{11}(1)+\frac1{12}X_{11}(0)$: the integers below $12$ seen from $12$ with all phases removed. It is the average harmony of the integers and contains no arithmetic.
\item \emph{Gamma.} It comes from the factor $\pi^{-s/2}\Gamma(s/2)$ of the functional equation, the place at infinity in Weil's language. It is a smooth integral, with no arithmetic, and it corrects for the growth $\frac1{2\pi}\log\frac\gamma{2\pi}$ of the mean density of zeros. Over $2\le N\le100$ it behaves like $-(\log N+1)$, while the pole behaves like $2\log N+3$.
\item \emph{Primes.} Exactly $\log12/(\sqrt\pi\,\varepsilon\cdot12)=2.4849/0.06381=38.94$: the three resonant divisors. The factor $1/(\sqrt\pi\,\varepsilon)$ is the height of a Gaussian peak; the finer the resolution, the taller and narrower the peak.
\item \emph{Zeros.} What is left: the chord of $12$ played at the $1517$ zeros. It is large and negative because it mirrors the prime term. The zeros carry the information of the primes with the opposite sign, over the common background of pole and Gamma.
\end{itemize}

\emph{6. The resolution and its cost.} The parameter $\varepsilon$ does two things at once. On the zeros, $e^{-\varepsilon^2\gamma^2}$ switches off the zeros above about $6/\varepsilon$ (here $2000$, which is why $1517$ zeros suffice). On the primes, it turns each resonance into a peak of width about $\varepsilon$ on the logarithmic scale. The weight must be Gaussian, or at least analytic: Cram\'er's weight $e^{-|\gamma|y}$ is not, and with it the pole and Gamma terms do not separate cleanly. To tell $\log N$ from $\log(N+1)$ one needs $\varepsilon\lesssim1/(4N)$, hence zeros up to height about $24N$. Seeing the primes up to $x$ through the zeros costs of the order of $x$ zeros. The duality is exact, but it is not cheap.

\emph{7. From $\log N$ to $\Lambda(N)$.} $A_\varepsilon(N)$ returns the sum over all divisors, and M\"obius inversion keeps $N$ alone: for $N=12$, $\log12-\log6-\log4+\log2=0$; for $N=8$, $\log8-\log4=\log2$; for $N=7$, $\log7$. With $\varepsilon=0.003$ and $N\le60$ every prime power appears with its value and every other integer gives $0$, to $3.7\cdot10^{-3}$ (Figure~\ref{fig:cramer}).

\emph{8. Near coincidences: where the difficulty lives.} Up to $N\approx70$ the fractional intervals $N/j$ fall far from every prime, and their peaks touch nothing: $R_\varepsilon(N)$ is negligible. Beyond that, some $N/j$ comes close to a prime $n$ without equalling it ($nj\approx N$, $nj\ne N$), and the Gaussian fires a little. This is the upward drift of $A_\varepsilon$ in Figure~\ref{fig:explicitterms}(d), $0.58$ at $N=100$. These near coincidences carry the fine-scale information of the primes: how they sit against the fractions of integers. Part~3 \cite{CE3} shows that the positivity of Weil's form at the windows of the zeros lives in exactly these terms. Controlling them requires information of the strength of pair correlation.

\emph{9. What is classical and what is the cross-energy's.} The explicit formula, Cram\'er's function, Landau's formula, Chebyshev's identity and M\"obius inversion are classical. What $\mathcal C_2$ contributes is the double reading. The same object detects the zeros as $N$ runs over the integers, because its wave vanishes there, and returns $\log N$ as it runs over the zeros. The weights $j^{-1/2}$ of its definition are exactly those that make the divisor sum come out, and its pole term is the cross-energy itself at $s=0$. The sum is linear and holomorphic in the zeros, so an off-line zero does not break it, and it does not see $\beta$. Seeing $\beta$ requires the sign at the filter or the growth of a mean square (Part~3, Section~8).

\section{What is proved, what is conditional, what is open}\label{sec:status}
\emph{Proved:}
\begin{itemize}
\item Lemma~\ref{lem:char} and Proposition~\ref{prop:mult} (the sieve structure);
\item Proposition~\ref{prop:mertens} (Legendre's main term is off by the factor $2e^{-\gamma_E}$);
\item Propositions~\ref{prop:explicit} and \ref{prop:V} (the race and its variance);
\item Proposition~\ref{prop:chimargin} and Theorem~\ref{thm:chilandau} (the margin of $\chi_{-3}$ and its criterion);
\item Theorem~\ref{thm:race} (the exact weighted race) and Corollary~\ref{cor:sandwich};
\item Theorem~\ref{thm:gcd};
\item Proposition~\ref{prop:rdiv} (the three forms as a Dirichlet series);
\item Proposition~\ref{prop:explicitC2} (the explicit formula for the cross-energy; unconditional).
\end{itemize}
\emph{Proved by citation:} Theorem~\ref{thm:shiu} (Shiu). \emph{Computed:} the four terms of Proposition~\ref{prop:explicitC2} for $2\le N\le100$ (Figures~\ref{fig:cramer} and~\ref{fig:explicitterms}, Table~\ref{tab:regimes}); Proposition~\ref{prop:chiverified}, the transition statistics, the zeros of $L(s,\chi_{-3})$ below $400$, the densities, and the twin-prime and Goldbach statistics.

\emph{Conditional:} Theorem~\ref{thm:dual} (RH and GRH; the version with $x^{\rho-1/2}$ is unconditional); the conclusions of Theorem~\ref{thm:race} under GRH; Theorem~\ref{thm:rusa} (GRH and LI); the energy statements of Proposition~\ref{prop:chislope} (GRH).

\emph{Open:} GRH for $L(s,\chi_{-3})$, which is as hard as RH; the twin prime and Goldbach conjectures; Conjectures~\ref{conj:hl} and \ref{conj:gold}.

The $6k\pm1$ structure organizes these questions clearly: the two series are the two characters modulo $3$. It does not make any of them easier.

\section*{Data and code}
All numbers and figures are produced by the Python scripts in the ancillary archive:
\begin{itemize}
\item \texttt{tanh\_f.py}, \texttt{fig\_tanh.py}: the smooth indicators, the energy \eqref{eq:energyF} and Figure~\ref{fig:tanh};
\item \texttt{lfun.py}: $L(s,\chi_{-3})$ via the Hurwitz zeta function, derivatives by Cauchy's formula, and $Z_\chi$;
\item \texttt{zeros.py}: the zeros of $L(s,\chi_{-3})$;
\item \texttt{margin\_chi.py}: $M_\chi$ at all prime powers up to $2^{27}$;
\item \texttt{bias.py}: $V_\chi$ and the density;
\item \texttt{consec.py}: transitions, runs and the limiting density;
\item \texttt{race\_data.py}: the characterization check, Mertens' factor, the counts, twins, Goldbach and $g_n$; \texttt{fix\_hl\_10nov.py} recomputes the two Hardy--Littlewood integrals by Gauss--Legendre quadrature (the first version used a uniform trapezoid rule, which was $0.15\%$ too high at $10^8$ for twins and $0.5\%$ too high for Goldbach) and redraws Figures~\ref{fig:twins} and~\ref{fig:goldbach};
\item \texttt{figures.py}: the figures;
\item (version 2, folder \texttt{v2\_dual}) \texttt{ceros.py}: zeros of $\zeta$ and $L(s,\chi_{-3})$ below $2000$; \texttt{dual.py}, \texttt{dualidad\_C2.py}: Theorem~\ref{thm:dual} and Table~\ref{tab:dual}; \texttt{reconstruir.py}: Figure~\ref{fig:waves};
\item (version 3, folder \texttt{v3\_explicit}) \texttt{cramer\_C2.py}: Figure~\ref{fig:cramer}; \texttt{c2\_explicit\_terms.py}: Figure~\ref{fig:explicitterms} and the numbers of Section~\ref{sec:explicitC2}; \texttt{c2\_regimes.py}: Table~\ref{tab:regimes}.
\end{itemize}
All the scripts listed are in the archive; \texttt{c2\_regimes.py} was rewritten on 10 November 2026 and reproduces Table~\ref{tab:regimes} to the digits printed.

\section*{Use of AI assistance}
The $6k\pm1$ framework and the questions are the author's \cite{Ca20}. Claude (Anthropic) was used as a research and writing aid: to derive and check proofs, to write and run the computations, to search the literature, and to draft text and figures. The author checked the results and is responsible for the content.

\end{document}